\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{needspace}
\definecolor{ink}{HTML}{184D63}
\definecolor{minusc}{HTML}{B4472E}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdftitle={Uniqueness of the infinite cluster without invariance in one direction},pdfauthor={Yan Ru Pei},pdfkeywords={percolation, uniqueness of the infinite cluster, Burton-Keane argument, insertion tolerance, half-space, half-plane, spin glass}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\V}{\mathbb V}
\newcommand{\HH}{\mathbb H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cT}{\mathcal T}
\newcommand{\1}{\mathbf 1}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{\bfseries Uniqueness of the infinite cluster\\ without invariance in one direction}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 24, 2026\\[3pt]\small\url{https://doi.org/10.5281/zenodo.25604335}}
\begin{document}
\maketitle
\begin{abstract}
Burton and Keane proved that a translation-invariant percolation process on \(\Z^d\) with finite energy has at most one infinite cluster. For \(d\ge2\) we consider processes on \(\Z^d\) and on the half-space \(\Z^{d-1}\times\{0,1,2,\dots\}\) that are invariant only under the translations in \(d-1\) directions, such as models with a boundary or with layered disorder. We show that there is at most one infinite cluster if every edge can be opened with a conditional probability that is bounded below. For bonds this can also be derived by combining a recent theorem of Hutchcroft and Pan with an argument of Gunaratnam, Panagiotis, Panis and Severo. We give a short self-contained proof, which also covers the clusters of one colour in a random colouring. Lower bounds at infinitely many heights are enough, on \(\Z^d\) in both vertical directions, if all other insertion probabilities are positive. Neither independence nor positive association is assumed. Invariance in \(d-2\) directions is not enough, for any \(d\ge3\), and positive insertion probabilities without a lower bound are not enough either. If the lower bounds hold for every colour, then in the half-plane there is at most one infinite one-colour cluster for all colours together. We apply the results to random-cluster models for all \(q>0\), to Ising and Potts models with boundary fields or random couplings, and to the overlap clusters of the Edwards--Anderson spin glass.
\end{abstract}

\section{Introduction}

Burton and Keane \cite{BK} proved that a translation-invariant percolation process on \(\Z^d\) with finite energy has at most one infinite cluster. If the process lives in a half-space, or if its parameters change from layer to layer, then its law is invariant only under the translations in \(d-1\) directions. We study the number of infinite clusters of such processes. Theorem~\ref{th:main} below says that there is at most one, if every edge is open with a conditional probability that is bounded below, given all other edges.

For bond percolation this can be derived from two recent papers. Hutchcroft and Pan \cite[Theorem~3.1]{HP} proved a relative version of the theorem of Burton and Keane. In our setting it shows that for every finite set of layers at most one infinite cluster meets the union of these layers in an infinite set. Gunaratnam, Panagiotis, Panis and Severo \cite[proof of Lemma~3.7]{GPPS} studied a percolation model of random currents in a half-space with a boundary field, which is invariant only under the horizontal translations. They show that the expected number of infinite clusters that meet a box of side \(R\) is \(o(R^{d-1})\), by counting branching boxes at many heights. Their argument also applies to the processes considered here, since it uses only a lower bound for the opening of edges and the horizontal invariance. Now suppose that there are two infinite clusters with positive probability. By the first result, one of them meets every layer in a finite set. By the horizontal invariance there is then a positive density of different infinite clusters of this kind near a fixed height, so the expected number of infinite clusters that meet a box of side \(R\) is at least \(cR^{d-1}\). This contradicts the second result.

The contributions of this paper are the following.
\begin{itemize}\setlength{\itemsep}{1pt}
\item We state uniqueness as a general theorem and give a self-contained proof, which uses the same count at many heights. It holds for bonds and for the clusters of one colour in a random colouring, and lower bounds are needed only at infinitely many heights, on \(\Z^d\) in both vertical directions, if all other insertion probabilities are positive (Theorem~\ref{th:main}). The proof extends to long horizontal edges and to other graphs in place of the vertical axis (Theorem~\ref{th:ext}).
\item Invariance in \(d-2\) directions is not enough, for any \(d\ge3\) (Theorem~\ref{th:two}).
\item In the half-plane there is at most one infinite one-colour cluster for all colours together, if the law is invariant under horizontal translations and the lower bounds hold for all colours (Theorem~\ref{th:half}). For bond processes on \(\Z^2\) that are invariant under all translations, the corresponding result is due to Klausen and Kravitz \cite{KK}.
\item We apply the results to independent edges in layers, to random-cluster models, to Ising and Potts models with fields and random couplings, and to spin glasses (Section~\ref{se:app}).
\end{itemize}
Other earlier results, which contain special cases, are described in Section~\ref{se:earlier}.

\subsection{Setting}

Let \(k\ge1\), let \(\N=\{0,1,2,\dots\}\), and let \(\V\) be \(\Z^k\times\N\) or \(\Z^k\times\Z\) with nearest-neighbour edges. The last coordinate of a vertex is its \emph{height}, and the other directions are called horizontal. For \(x\in\Z^k\) let \(\theta_x\) be the translation by \((x,0)\). We consider two kinds of random configurations.

\emph{Bonds.} Every edge of \(\V\) is open or closed. The clusters are the connected components of the graph formed by all vertices and the open edges. For a finite set \(F\subset\V\) let \(E(F)\) be the set of edges with both ends in \(F\). We say that \(F\) is open if all edges of \(E(F)\) are open. The configuration off \(F\) is its restriction to the edges that are not in \(E(F)\).

\emph{Colours.} Every vertex has a colour from a finite set, and \(a\) is one of the colours. The clusters, or \(a\)-clusters, are the connected components of the graph induced by the vertices of colour \(a\). We say that \(F\) is open if all its vertices have colour \(a\). The configuration off \(F\) is its restriction to the vertices outside \(F\).

In both cases let \(p_F\) be the conditional probability that \(F\) is open, given the configuration off \(F\). We consider the following hypotheses on the law \(\Prob\) of the configuration.
\begin{enumerate}
\item[(A1)] \(\Prob\) is invariant under \(\theta_x\) for all \(x\in\Z^k\).
\item[(A2)] \(p_F>0\) almost surely for every finite \(F\subset\V\).
\item[(A3)] There is a set \(\cH\) of heights, unbounded above and, if \(\V=\Z^k\times\Z\), also unbounded below, such that for every \(n\)
\[
 \lim_{\delta\to0}\ \sup_{h\in\cH}\ \Prob\bigl(p_{Q_n\times\{h\}}<\delta\bigr)=0,\qquad Q_n=\{0,\dots,n-1\}^k .
\]
\end{enumerate}
A simple condition implies (A2) and (A3). Suppose that there is \(\delta>0\) such that every single edge is open, or every single vertex has colour \(a\), with conditional probability at least \(\delta\) given the rest of the configuration. We call this \emph{uniform insertion tolerance}. If \(A\) is an event that depends on the configuration off \(F\), and \(e_1,\dots,e_m\) are the edges of \(E(F)\), then \(\Prob(A,\ e_1,\dots,e_j\text{ open})\ge\delta\,\Prob(A,\ e_1,\dots,e_{j-1}\text{ open})\) for every \(j\). So \(p_F\ge\delta^{|E(F)|}\), and \(p_F\ge\delta^{|F|}\) for colours. In (A3) we may take all heights. Nothing is assumed about closing edges.

More generally, it is enough to check single edges or vertices. For an edge or a vertex \(e\) let \(p_e\) be the conditional probability that \(e\) is open, or has colour \(a\), given the rest of the configuration. Suppose that \(p_e>0\) almost surely for all \(e\), and that
\begin{equation}\label{eq:single}
 \lim_{\delta\to0}\ \sup_e\ \Prob(p_e<\delta)=0,
\end{equation}
where the supremum is over the horizontal edges, or over the vertices, with height in a set \(\cH\) as in (A3). Then (A2) and (A3) hold. For (A2) we open the edges of \(E(F)\) one after the other. For (A3) we note that by \eqref{eq:single} for every \(\varepsilon>0\) there is \(\varepsilon'>0\) with \(\Prob(A,\ e\text{ open})\ge\varepsilon'\) for all these \(e\) and all events \(A\) that do not depend on \(e\) and have \(\Prob(A)\ge\varepsilon\). Let \(F=Q_n\times\{h\}\) with \(h\in\cH\), and let \(\Prob(p_F<\delta)\ge\varepsilon\). We apply this to \(A=\{p_F<\delta\}\) and to the edges of \(E(F)\), or to the vertices of \(F\), one after the other. So \(\Prob(p_F<\delta,\ F\text{ open})\ge\varepsilon''\), where \(\varepsilon''>0\) depends only on \(\varepsilon\) and \(n\). This probability is at most \(\delta\). Hence \(\Prob(p_F<\delta)<\varepsilon\) for all \(\delta<\varepsilon''\) and all \(h\in\cH\).

\subsection{Results}

\begin{theorem}\label{th:main}
Assume \textup{(A1)}, \textup{(A2)} and \textup{(A3)}. Then almost surely there is at most one infinite cluster.
\end{theorem}

In particular (with \(d=k+1\)), on \(\Z^d\) with \(d\ge2\) and on \(\Z^{d-1}\times\N\), uniform insertion tolerance and invariance under the translations in the first \(d-1\) directions imply uniqueness. For general laws one cannot give up a second direction.

\begin{theorem}\label{th:two}
For every \(d\ge3\) there is a bond percolation process on \(\Z^d\) which is invariant under the translations in the first \(d-2\) directions, is uniformly insertion tolerant, and has infinitely many infinite clusters with positive probability.
\end{theorem}

The process in our proof is strongly dependent. We do not know whether there is an example with independent edges.

The hypothesis (A3) cannot be dropped either, even for independent edges (Section~\ref{se:sharp}). In Section~\ref{se:ext} we extend Theorem~\ref{th:main} to horizontal edges of arbitrary length, and to \(\Z^k\times G\) for graphs \(G\) in which every finite set can be separated from infinity by a bounded number of vertices.

Theorem~\ref{th:main} is a statement about one colour. Two infinite clusters of different colours can coexist, for example in independent site percolation on \(\Z^3\) with two colours of probability \(1/2\) \cite{CR}. In the half-plane this is not possible. Let \(\HH=\Z\times\N\), and call the vertices of height \(0\) the bottom row. The dual \(\HH^*\) has the vertices \((x+\frac12,y+\frac12)\) with \(x\in\Z\) and \(y\in\N\), and nearest-neighbour edges. Every edge \(e^*\) of \(\HH^*\) crosses one edge \(e\) of \(\HH\), which is not in the bottom row. Given a bond configuration on \(\HH\), the edge \(e^*\) is open if and only if \(e\) is closed.

\begin{theorem}\label{th:half}
\begin{enumerate}
\item[\textup{(i)}] Let the vertices of\/ \(\HH\) be coloured with finitely many colours. Assume \textup{(A1)}, and \textup{(A2)} and \textup{(A3)} for every colour. Then almost surely there is at most one infinite one-colour cluster, for all colours together.
\item[\textup{(ii)}] Consider a bond percolation process on \(\HH\) such that \textup{(A1)}, \textup{(A2)} and \textup{(A3)} hold for the process and for its dual on \(\HH^*\), and such that every edge of the bottom row is closed with positive conditional probability given all other edges. Then almost surely there is at most one infinite cluster, primal and dual clusters together.
\end{enumerate}
\end{theorem}

\subsection{Why the usual count fails, and the idea of the proof}

Suppose that there are at least three infinite clusters with positive probability, and consider a box in \(\Z^k\times\N\) with horizontal side \(R\) and a large fixed height. In the argument of Burton and Keane, a finite modification creates branching points, whose removal splits an infinite cluster into three infinite parts. By invariance they have a positive density. The number of branching points in a box is at most the number of its boundary vertices, and this is a contradiction if the density is positive in the whole box. Under (A1) we only know that the density is positive near the bottom, and it could tend to zero with the height. So the number of branching points in the box may be only of order \(R^k\). This is also the order of the number of vertices in the top of the box, and there is no contradiction.

We remove the branching sets near the bottom. This leaves at least \(cR^k\) different infinite clusters, and almost all of them have to pass every height in the box. Now we choose a side length \(n\) that depends only on \(c\). At every height a positive fraction of the horizontal cubes of side \(n\) meet at least three of these clusters. A cube of this kind is a new branching set if it is open. If the height is in \(\cH\), it is open with a conditional probability that is bounded below, independently of the height. So there are at least \(c'R^k\) branching sets at each of these heights, with the same \(c'>0\). With \(J\) heights we get \(Jc'R^k\) branching sets in a box whose top has only about \(R^k\) vertices. This is a contradiction if \(J\) is large.

\subsection{Earlier work}\label{se:earlier}

In the theorem of Burton and Keane \cite{BK}, finite energy means that every edge can be opened and closed with positive conditional probability, or that every vertex can take every colour. It is called uniform if these probabilities are bounded below. Gandolfi, Keane and Newman \cite[Theorem~1]{GKN} extended the result to long-range models, with insertion only, and to \(\Z^d\times\N\). On \(\Z^d\times\N\) they assume that the law is also invariant under the upward shift. This excludes models in which the boundary has an influence. In exchange they need no uniform lower bound.

\emph{Invariance in some directions only.} The consequence of \cite[Theorem~3.1]{HP} for bond percolation, which we described above, needs only (A1) and (A2) and no uniform lower bound. So the role of (A3) is to exclude infinite clusters that meet every layer in a finite set. Without (A3) there can be infinitely many of them (Section~\ref{se:sharp}). Benjamini and Kozma \cite[Theorem~2]{BKo} excluded them for independent percolation with constant \(p\) on \(\Z\times G\), if every finite set in \(G\) can be separated from infinity by a bounded number of edges. This contains the independent case with constant \(p\) in the plane and in the half-plane. They follow the clusters to large distances in \(G\), where these must have many vertices, and they use independence and the closing of edges. De Lima, Martineau, Sanna and Valesin \cite[Theorem~1.1]{LMSV} considered independent percolation on \(\Z^d\), where the edges in the sublattice \(\Z^s\times\{0\}\) are open with probability \(q\) and all others with probability \(p\), a model studied before in \cite{NW,IJM}. They prove uniqueness for \(p\ne p_c(d)\), the critical value for \(q=p\), and all \(s\), and for \(p=p_c(d)\) if \(s=d-1\). They also explain why the usual count gives no contradiction. For \(s=d-1\) and \(p\le p_c(d)\) they deduce from the branching points in the hyperplane \(\Z^{d-1}\times\{0\}\) that a positive fraction of the vertices at a large height are connected to the hyperplane. This contradicts the theorem of Barsky, Grimmett and Newman \cite{BGN} that critical independent percolation has no infinite cluster in a half-space. For a loop model in the half-plane with killing at the boundary, uniqueness was proved by Lupu \cite[Proposition~5.1]{Lu}, who uses that the loops above a given height have a shifted copy of the original law.

\emph{Counting at many heights.} The count at many heights, which is Steps~3 and~4 of our proof, has been used before. In \cite[proof of Lemma~3.7]{GPPS} it is shown that the probability that three infinite clusters meet a box of fixed size at height \(h\) tends to \(0\) as \(h\to\infty\), since otherwise insertion tolerance would give too many branching boxes. The authors deduce the bound \(o(R^{d-1})\) above, and that an infinite cluster which contains a boundary vertex contains infinitely many of them. A similar argument for the random-cluster measures of real-valued spin models is in \cite[Claim~3.15]{GKPPS}, and one for overlap clusters in the half-plane is in \cite[Section~3]{PeiO}. For spin glasses in the half-plane, Arguin, Damron, Newman and Stein \cite{ADNS} average over the heights to obtain a translation-invariant limit. In the first part of our proof we use the branching sets near height \(0\) in place of the theorem of Hutchcroft and Pan.

We found no earlier statement of Theorem~\ref{th:main} in this generality, and no earlier example as in Theorem~\ref{th:two}.

\emph{The half-plane.} Klausen and Kravitz \cite[Theorems~1.1 and~1.2]{KK} proved that there is at most one infinite cluster in the half-plane, primal and dual clusters together, for bond percolation processes on \(\Z^2\) that are invariant under all translations and have finitely many infinite clusters. By the theorem of Burton and Keane the last condition holds under uniform finite energy. Tim\'ar \cite{Ti} extended this to parabolic unimodular random planar maps, with insertion and deletion tolerance as an alternative condition, and showed that there is coexistence in hyperbolic ones if the process and its dual both have infinite clusters. In Theorem~\ref{th:half} only the horizontal translations are used, so the process does not have to be the restriction of a process on \(\Z^2\). The planar argument, in which a cluster that touches the bottom row on both sides traps the other one, is that of \cite[Proposition~2.7]{KK}. The case of the two values of the overlap in a spin glass is in \cite[Theorem~2(i)]{PeiO}, with a longer proof that is restricted to the half-plane.

\section{Proof of Theorem~\ref{th:main}}

\subsection{Trifurcation sets}

A configuration determines a subgraph \(\eta\) of \(\V\), which consists of all vertices and the open edges, or of the vertices of colour \(a\) and the edges between them. For a finite set \(U\subset\V\) let \(\eta\setminus U\) be the graph \(\eta\) without the vertices in \(U\) and the edges at these vertices. Two disjoint sets are adjacent in a graph if one of its edges joins them.

Let \(F\subset\V\) be finite and connected in \(\V\). We call \(F\) a \emph{trifurcation set} of \(\eta\) (a branching set in the introduction) if \(F\) is open and if \(C\setminus F\) has at least three infinite components, where \(C\) is the cluster of \(\eta\) that contains \(F\). \emph{Opening} \(F\) means changing the configuration so that all edges of \(E(F)\) are open, or all vertices of \(F\) have colour \(a\). Opening \(F\) does not change \(\eta\setminus F\). The next three lemmas hold for every subgraph \(\eta\) of \(\V\), and we shall apply them also to \(\eta\setminus W\) for a finite set \(W\).

\begin{lemma}\label{le:open}
Let \(F\) be finite and connected in \(\V\). If at least three infinite clusters of \(\eta\) meet \(F\), then \(F\) is a trifurcation set after opening \(F\).
\end{lemma}
\begin{proof}
Let \(C\) be an infinite cluster of \(\eta\) that meets \(F\). Since \(F\) is finite and the degrees are finite, \(C\setminus F\) has an infinite component. It is adjacent in \(\eta\) to \(C\cap F\), and the edges between them are not changed. So after opening \(F\) it is contained in the cluster of \(F\). It is a component of \(\eta\setminus F\), and different \(C\) give different components.
\end{proof}

\begin{lemma}\label{le:tree}
Let \(F_1,\dots,F_m\) be pairwise disjoint trifurcation sets of \(\eta\), and let \(U=F_1\cup\dots\cup F_m\). Then \(\eta\setminus U\) has at least \(m\) infinite clusters that are adjacent to \(U\) in \(\eta\).
\end{lemma}
\begin{proof}
Let \(H\) be the graph whose nodes are \(F_1,\dots,F_m\) and the clusters of \(\eta\setminus U\) that are adjacent to \(U\) in \(\eta\). Two nodes are joined in \(H\) if they are adjacent in \(\eta\). The graph \(H\) is finite. Let \(I\) be the set of the nodes that are infinite clusters.

Fix \(i\), let \(H_0\) be the component of \(H\) that contains \(F_i\), and let \(K_1,K_2,K_3\) be infinite components of \(C\setminus F_i\), where \(C\) is the cluster of \(\eta\) that contains \(F_i\). Let \(K_s'\) be an infinite component of \(K_s\setminus U\). It is a cluster of \(\eta\setminus U\). If \(K_s\cap U=\emptyset\), then \(K_s'=K_s\) is adjacent to \(F_i\). Otherwise \(K_s'\) is adjacent to \(K_s\cap U\). So \(K_s'\in I\), and \(K'_s\in H_0\) since \(C\) is connected. The sets \(F_j\) are connected in \(\eta\), so a path in \(H\) that avoids \(F_i\) corresponds to a connected subset of \(\eta\setminus F_i\). Hence \(K_1',K_2',K_3'\) lie in different components of \(H_0\setminus F_i\).

Let \(T\) be a spanning tree of \(H_0\), and let \(T'\) be the smallest subtree of \(T\) that contains \(I\cap H_0\). At least three components of \(T\setminus F_i\) contain elements of \(I\). So \(F_i\in T'\), and the degree of \(F_i\) in \(T'\) is at least \(3\). This holds for every \(F_i\) in \(H_0\). All leaves of \(T'\) belong to \(I\). The number of leaves of a finite tree with at least two nodes is \(2+\sum(\deg-2)\), where the sum is over the nodes that are not leaves. So \(H_0\) contains at least as many elements of \(I\) as sets \(F_i\). The lemma follows by summing over the components of \(H\) that contain some \(F_i\).
\end{proof}

\begin{lemma}\label{le:more}
Let \(U\subset W\) be finite. The number of infinite clusters of \(\eta\setminus W\) that are adjacent to \(W\) in \(\V\) is not smaller than the number of infinite clusters of \(\eta\setminus U\) that are adjacent to \(U\) in \(\eta\).
\end{lemma}
\begin{proof}
Let \(C\) be an infinite cluster of \(\eta\setminus U\) that is adjacent to \(U\), and let \(C'\) be an infinite component of \(C\setminus W\). It is a cluster of \(\eta\setminus W\). If \(C\cap W=\emptyset\), then \(C'=C\) is adjacent to \(U\subset W\). Otherwise \(C'\) is adjacent to \(C\cap W\). Different \(C\) give different \(C'\).
\end{proof}

\subsection{The number of infinite clusters}

Let \(N\) be the number of infinite clusters. The next lemma is due to Newman and Schulman \cite{NS} in the invariant case. We need it for (A1) and give a proof. We use the following fact.
\begin{equation}\label{eq:tail}
\begin{minipage}{0.86\linewidth}
Let \(A\) be an event that is invariant under all \(\theta_x\), and let \(F\subset\V\) be finite. Then \(A\) agrees up to a null set with an event that depends only on the configuration off \(F\).
\end{minipage}
\end{equation}
Indeed, for \(\varepsilon>0\) there is an event \(A_\varepsilon\) that depends on finitely many edges or vertices, with \(\Prob(A\,\triangle\,A_\varepsilon)<\varepsilon\). By (A1) also \(\Prob(A\,\triangle\,\theta_xA_\varepsilon)<\varepsilon\), and \(\theta_xA_\varepsilon\) depends only on the configuration off \(F\) if \(x\) is large.

\begin{lemma}\label{le:N}
If \textup{(A1)} and \textup{(A2)} hold, then \(N\in\{0,1,\infty\}\) almost surely.
\end{lemma}
\begin{proof}
Suppose that \(\Prob(N=n)>0\) for some \(n\) with \(2\le n<\infty\). There is a finite box \(B\) such that with positive probability \(N=n\) and all infinite clusters meet \(B\). Let \(M\) be the event that after opening \(B\) there is exactly one infinite cluster. It depends only on the configuration off \(B\). If \(N=n\) and all infinite clusters of \(\eta\) meet \(B\), then \(M\) occurs, because an infinite cluster after opening \(B\) contains an infinite component of \(\eta\setminus B\), and this is contained in an infinite cluster of \(\eta\) and is adjacent to \(B\) in \(\eta\). So \(\Prob(M,N=n)>0\). By \eqref{eq:tail} and (A2)
\[
 \Prob(M,\ N=n,\ B\text{ open})=\E\bigl[\1_{M\cap\{N=n\}}\,p_B\bigr]>0 .
\]
But \(N=1\) if \(M\) occurs and \(B\) is open. This is a contradiction.
\end{proof}

For Theorem~\ref{th:main} we need only the case \(n=2\). The general statement is used in the proof of Theorem~\ref{th:two}.

\subsection{The proof}

Suppose that \(\Prob(N\ge2)>0\). Since \(\Prob(N=2)=0\) by Lemma~\ref{le:N}, we have \(\Prob(N\ge3)>0\). We write \(|\cdot|\) for the number of elements and \(o(|D|)\) for quantities whose ratio to \(|D|\) tends to \(0\) as \(R\to\infty\), with all other parameters fixed. The main idea is shown in Figure~\ref{fi:proof}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[scale=0.92,>=stealth]
 \draw[gray!70] (0,0)--(13,0);
 \draw[dashed,gray!80] (0.3,0)--(0.3,4.5)--(12.7,4.5)--(12.7,0);
 \foreach \x/\u/\v/\w in {1.5/0.9/1.5/2.2,4.0/3.3/3.9/4.6,6.5/5.8/6.6/7.3,9.0/8.4/9.1/9.8,11.3/10.8/11.4/12.1}{
  \draw[ink,line width=0.9pt] (\x-0.2,0.55) .. controls (\u+0.1,1.2) and (\u-0.2,2.6) .. (\u,4.9);
  \draw[ink,line width=0.9pt] (\x,0.55) .. controls (\v+0.3,1.6) and (\v-0.2,3.1) .. (\v,4.9);
  \draw[ink,line width=0.9pt] (\x+0.2,0.55) .. controls (\w,1.1) and (\w+0.2,2.9) .. (\w,4.9);
  \fill[white] (\x-0.38,0.02) rectangle (\x+0.38,0.6);
  \draw[fill=gray!25] (\x-0.38,0.02) rectangle (\x+0.38,0.6);
 }
 \foreach \h in {1.7,2.7,3.7}{
  \foreach \i in {0,...,5} \draw[minusc,line width=1.1pt] (0.42+2.05*\i,\h)--(2.32+2.05*\i,\h);
 }
 \node[right] at (12.8,1.7) {\small\(h_1\)};
 \node[right] at (12.8,2.7) {\small\(h_2\)};
 \node[right] at (12.8,3.7) {\small\(h_3\)};
 \node[below] at (6.5,-0.02) {\small boxes \(B_x\), removed};
\end{tikzpicture}
\caption{The proof for \(\Z^k\times\N\). Trifurcation boxes at the bottom are removed. A positive density of different infinite clusters is left, and all but a negligible number of them pass every height. So at each height \(h_j\in\cH\) a positive fraction of the cubes (red) meet at least three of them and become trifurcation sets with a probability that is bounded below independently of \(j\). With many good heights this gives more trifurcation sets than the dashed box has boundary vertices.}
\label{fi:proof}
\end{figure}

\emph{Step 1: many branches near height \(0\).} We can choose \(\ell\) so that with positive probability at least three infinite clusters meet the box \(B=\{(x,h)\in\V:\ |x_i|\le\ell\text{ for all }i,\ |h|\le\ell\}\). By Lemma~\ref{le:open} and (A2), as in the proof of Lemma~\ref{le:N}, the probability \(c_0\) that \(B\) is a trifurcation set of \(\eta\) is positive. For \(x\in S=(2\ell+1)\Z^k\) let \(B_x=\theta_xB\). These boxes are pairwise disjoint. For a multiple \(R\) of \(2\ell+1\) let
\[
 S_R=S\cap[-R,R]^k,\qquad W=\bigcup_{x\in S_R}B_x,\qquad D=\{-R-\ell-1,\dots,R+\ell+1\}^k .
\]
Let \(\kappa\) be the number of infinite clusters of \(\eta\setminus W\) that are adjacent to \(W\) in \(\V\). We apply Lemma~\ref{le:tree} to the trifurcation sets among the boxes \(B_x\), \(x\in S_R\), and then Lemma~\ref{le:more}. So \(\kappa\) is at least the number of these sets, and with \(c=c_0/(2(2\ell+1)^k)\) we get, for large \(R\),
\begin{equation}\label{eq:kappa}
 \E\kappa\ge c_0|S_R|\ge c|D| .
\end{equation}

\emph{Step 2: the branches reach all heights.} We choose \emph{levels} \(L_1,L_2,\dots\). If \(\V=\Z^k\times\N\), then \(L_j=\{h_j\}\) with \(\ell<h_1<h_2<\dots\) in \(\cH\), and we put \(\Sigma_j=\{0,\dots,h_j\}\). If \(\V=\Z^k\times\Z\), then \(L_j=\{h_j^-,h_j^+\}\) with \(\ell<h_1^+<h_2^+<\dots\) and \(-\ell>h_1^->h_2^->\dots\) in \(\cH\), and \(\Sigma_j=\{h_j^-,\dots,h_j^+\}\). Fix \(j\). Let \(C\) be one of the clusters counted by \(\kappa\). It has a vertex adjacent to \(W\), and this vertex lies in \(D\times\Sigma_j\). Since \(C\) is infinite and connected, it contains a vertex of \(D\times L_j\) or of \(\partial D\times\Sigma_j\), where \(\partial D\) is the set of the vertices of \(D\) that have a neighbour in \(\Z^k\setminus D\). Different clusters are disjoint. So at least \(\kappa-|\partial D||\Sigma_j|=\kappa-o(|D|)\) different infinite clusters of \(\eta\setminus W\) meet \(D\times L_j\).

\emph{Step 3: trifurcation sets at every level.} Choose \(n\) with \(4n^{-k}\le c/2\), and then \(\delta>0\) with \(\Prob(p_{Q_n\times\{h\}}<\delta)\le c/8\) for all \(h\in\cH\). This is possible by (A3), and \(n\) and \(\delta\) do not depend on \(R\) or \(j\). Let \(\cT_j\) be a family of pairwise disjoint sets \(\theta_x(Q_n\times\{h\})\subset D\times L_j\), with \(h\in L_j\), which cover all but \(o(|D|)\) vertices of \(D\times L_j\). There are at most \(2n^{-k}|D|\) of them. For \(Q\in\cT_j\) let \(a_Q\) be the number of infinite clusters of \(\eta\setminus W\) that meet \(Q\). Then \(a_Q\le n^k\), and by Step~2
\[
 n^k\,\bigl|\{Q\in\cT_j:\ a_Q\ge3\}\bigr|\ \ge\ \sum_{Q\in\cT_j}(a_Q-2)\ \ge\ \kappa-4n^{-k}|D|-o(|D|).
\]
By \eqref{eq:kappa} and the choice of \(n\)
\begin{equation}\label{eq:aQ}
 \sum_{Q\in\cT_j}\Prob(a_Q\ge3)\ \ge\ n^{-k}\Bigl(\frac c2|D|-o(|D|)\Bigr).
\end{equation}
The set \(Q\) is disjoint from \(W\), since the heights in \(L_j\) have absolute value larger than \(\ell\). Let \(G_Q\) be the event that \(Q\) is a trifurcation set of \(\eta\setminus W\) after opening \(Q\). It depends only on the configuration off \(Q\), and \(\{a_Q\ge3\}\subset G_Q\) by Lemma~\ref{le:open}, applied to \(\eta\setminus W\). If \(G_Q\) occurs and \(Q\) is open, then \(Q\) is a trifurcation set of \(\eta\setminus W\). So this has probability at least
\[
 \E[\1_{G_Q}p_Q]\ \ge\ \delta\bigl(\Prob(a_Q\ge3)-\Prob(p_Q<\delta)\bigr)\ \ge\ \delta\Bigl(\Prob(a_Q\ge3)-\frac c8\Bigr).
\]
Here we used (A1) for \(p_Q\). Let \(\tau_j\) be the number of \(Q\in\cT_j\) that are trifurcation sets of \(\eta\setminus W\). By \eqref{eq:aQ} and \(|\cT_j|\le2n^{-k}|D|\),
\begin{equation}\label{eq:tau}
 \E\tau_j\ \ge\ \delta n^{-k}\Bigl(\frac c4|D|-o(|D|)\Bigr).
\end{equation}

\emph{Step 4: too many trifurcation sets.} Fix \(J\). Apply Lemma~\ref{le:tree} to the graph \(\eta\setminus W\) and to all trifurcation sets in \(\cT_1\cup\dots\cup\cT_J\). Let \(U\) be their union. Then \((\eta\setminus W)\setminus U\) has at least \(\tau_1+\dots+\tau_J\) infinite clusters that are adjacent to \(U\). Let \(D^+=\{-R-\ell-2,\dots,R+\ell+2\}^k\), and let \(\Sigma^+\) be the set of all heights at distance at most \(1\) from \(\Sigma_J\). Each of these clusters has a vertex in \(D^+\times\Sigma^+\) and is infinite, so it contains a vertex of \(D^+\times\Sigma^+\) that has a neighbour in \(\V\) outside this set. There are at most \(2|D^+|+|\partial D^+||\Sigma^+|=2|D|+o(|D|)\) such vertices. Hence \(\tau_1+\dots+\tau_J\le2|D|+o(|D|)\). With \eqref{eq:tau} we get, as \(R\to\infty\),
\[
 J\,\delta n^{-k}\,\frac c4\ \le\ 2 .
\]
This is false for large \(J\), because \(c\), \(n\) and \(\delta\) do not depend on \(J\). So \(\Prob(N\ge2)=0\), and Theorem~\ref{th:main} is proved.\qed

\section{Long horizontal edges and other cross-sections}\label{se:ext}

Let \(G\) be an infinite, connected and locally finite graph. We consider bond percolation on the graph with vertex set \(\Z^k\times G\) that has all \emph{horizontal} edges \(\{(x,h),(y,h)\}\), \(x\ne y\), of any length \(|x-y|=\max_i|x_i-y_i|\), and the \emph{vertical} edges \(\{(x,h),(x,h')\}\) with \(\{h,h'\}\) an edge of \(G\). A horizontal edge is a nearest-neighbour edge if \(\{x,y\}\) is an edge of \(\Z^k\). For finite \(F\subset\Z^k\times G\) let \(E(F)\) now be the set of the vertical edges and of the horizontal nearest-neighbour edges with both ends in \(F\). With this \(E(F)\) we define \(p_F\) as before. The set \(F\) is now called connected if it is connected by the edges in \(E(F)\).

\begin{theorem}\label{th:ext}
Suppose that the law is invariant under the translations \(\theta_x\), \(x\in\Z^k\), that almost surely \(p_F>0\) for all finite \(F\), and that almost surely every vertex has only finitely many open edges. Suppose also that there are a number \(K\) and pairwise disjoint sets \(L_1,L_2,\dots\subset G\) with \(|L_j|\le K\) such that
\begin{enumerate}
\item[\textup{(a)}] for every finite \(S\subset G\) and all large \(j\), the set \(L_j\) is disjoint from \(S\), and the components of \(G\setminus L_j\) that meet \(S\) are finite;
\item[\textup{(b)}] \(\lim_{\delta\to0}\sup\{\Prob(p_{Q_n\times\{h\}}<\delta):\ h\in L_1\cup L_2\cup\dots\}=0\) for every \(n\).
\end{enumerate}
Then almost surely there is at most one infinite cluster.
\end{theorem}

For \(G=\N\) and \(G=\Z\) we can take \(L_j=\{h_j\}\) and \(L_j=\{h_j^-,h_j^+\}\). If every finite set in \(G\) can be separated from infinity by removing at most \(K\) edges, then sets \(L_j\) with (a) exist. We choose at most \(K\) edges that separate from infinity a finite set \(S_j'\), which contains the ball of radius \(j\) around a fixed vertex and the sets \(L_i\) with \(i<j\). Let \(T_j\) be the union of the components of the vertices of \(S_j'\) after the removal of these edges, and let \(L_j\) be the set of the vertices outside \(T_j\) that have a neighbour in \(T_j\). So Theorem~\ref{th:ext} contains the result of Benjamini and Kozma \cite[Theorem~2]{BKo}, which is trivial for finite \(G\). They also show that a condition on \(G\) is needed even for independent percolation with constant \(p\): there is a graph \(G\) of subexponential growth such that critical percolation on \(\Z\times G\) has infinitely many infinite clusters \cite[Theorem~1]{BKo}. For \(G=\Z^2\) there are no sets \(L_j\) with (a), and by Theorem~\ref{th:two} the conclusion can fail even under uniform insertion tolerance.

\begin{proof}
Lemmas~\ref{le:open}, \ref{le:tree}, \ref{le:more} and~\ref{le:N} and their proofs hold without change for sets \(F\) that are connected in the sense above, since the open graph \(\eta\) is locally finite. All sets that we use are connected in this sense. We describe the changes in the rest of the proof. Suppose that \(\Prob(N\ge2)>0\), so that \(\Prob(N\ge3)>0\). We call a set \(F\) \emph{\(r\)-short} if all open horizontal edges with an end in \(F\) have length at most \(r\). For a finite set \(S\subset G\) and large \(j\) let \(\Sigma_j(S)\) be the union of \(L_j\) and of the components of \(G\setminus L_j\) that meet \(S\). This set is finite, it contains \(S\), and every edge of \(G\) that leaves it has an end in \(L_j\).

\emph{Step 1.} As before there are a finite connected set \(S_0\subset G\) and an \(\ell\) such that \(B=\{-\ell,\dots,\ell\}^k\times S_0\) is a trifurcation set with positive probability. Since degrees are finite, there is \(r\ge1\) such that \(B\) is an \(r\)-short trifurcation set with a probability \(c_0>0\). Define \(S_R\) and \(W\) as before, let \(D=\{-R-\ell-r,\dots,R+\ell+r\}^k\), and let \(\kappa\) be the number of the \(x\in S_R\) such that \(B_x\) is an \(r\)-short trifurcation set. Then \(\E\kappa\ge c|D|\) for large \(R\), with \(c>0\) that depends only on \(c_0\), \(\ell\) and \(k\).

\emph{Step 2.} Let \(S_0^+\) consist of \(S_0\) and its neighbours. By (a) we can omit finitely many \(L_j\) and assume that \(\Sigma_j=\Sigma_j(S_0^+)\) is defined and \(L_j\cap S_0^+=\emptyset\) for all \(j\). Let \(Z_j\) be the number of vertices in \(D\times\Sigma_j\) that have an open horizontal edge to a vertex outside this set. For every \(h\) the probability that \((0,h)\) has an open horizontal edge of length at least \(m\) tends to \(0\) as \(m\to\infty\). So \(\E Z_j=o(|D|)\) for fixed \(j\).

Let \(U\) be the union of the \(r\)-short trifurcation sets among the \(B_x\), \(x\in S_R\). By Lemma~\ref{le:tree}, \(\eta\setminus U\) has at least \(\kappa\) infinite clusters \(C\) that are adjacent to \(U\) in \(\eta\). Every such \(C\) has a vertex in \(D\times\Sigma_j\), since \(U\) is \(r\)-short. Let \(C'\) be an infinite component of \(C\setminus W\). If \(C\cap W=\emptyset\), then \(C'=C\). Otherwise \(C'\) is adjacent in \(\eta\) to a vertex of \(C\cap W\). So \(C'\) has a vertex in \(D\times\Sigma_j\), or \(C\) contains one of the vertices counted by \(Z_j\). In the first case \(C'\) meets \(D\times L_j\) or contains one of the vertices counted by \(Z_j\), since it is infinite and connected. Hence every \(C\) for which \(C'\) does not meet \(D\times L_j\) contains a vertex counted by \(Z_j\). Different \(C\) are disjoint. So at least \(\kappa-Z_j\) infinite clusters of \(\eta\setminus W\) meet \(D\times L_j\).

\emph{Step 3.} Choose \(n\) with \(2Kn^{-k}\le c/2\), and \(\delta>0\) such that the probability in (b) is at most \(c/(4K)\) for this \(\delta\) and for all \(h\). The families \(\cT_j\) now have at most \(Kn^{-k}|D|\) elements. As in \eqref{eq:aQ} and \eqref{eq:tau}, the expected number of sets \(Q\in\cT_j\) that are trifurcation sets of \(\eta\setminus W\) is at least \(\delta n^{-k}(\frac c4|D|-o(|D|))\). For every \(j\) we choose \(r_j\) such that \(Q_n\times\{h\}\) is \(r_j\)-short with probability at least \(1-\delta c/(8K)\) for all \(h\in L_j\). Let \(\tau_j\) be the number of the \(Q\in\cT_j\) that are \(r_j\)-short trifurcation sets of \(\eta\setminus W\). Then \(\E\tau_j\ge\delta n^{-k}(\frac c8|D|-o(|D|))\).

\emph{Step 4.} Fix \(J\), and let \(U\) now be the union of the sets counted by \(\tau_1,\dots,\tau_J\). At least \(\tau_1+\dots+\tau_J\) infinite clusters of \((\eta\setminus W)\setminus U\) are adjacent to \(U\). Let \(S\) consist of \(L_1\cup\dots\cup L_J\) and its neighbours, let \(m\) be large enough that \(\Sigma_m(S)\) is defined, and let \(D''\) be the cube \(D\) enlarged by \(\max_{j\le J}r_j\) on each side. Each of these clusters has a vertex in \(D''\times\Sigma_m(S)\). So it contains a vertex of \(D''\times L_m\), or a vertex of \(D''\times\Sigma_m(S)\) that has an open horizontal edge to the complement of this set. The expected number of vertices of the second kind is \(o(|D|)\), as in Step~2. Hence \(\E(\tau_1+\dots+\tau_J)\le K|D|+o(|D|)\) and \(J\,\delta n^{-k}c/8\le K\). This is false for large \(J\).
\end{proof}

If all horizontal edges are nearest-neighbour edges, the same proof works for the clusters of one colour on \(\Z^k\times G\).

\section{Proof of Theorem~\ref{th:half}}

(i) By Theorem~\ref{th:main} there is at most one infinite cluster of each colour. Suppose that for two colours \(a\ne b\) the event \(A\) that there are an infinite \(a\)-cluster and an infinite \(b\)-cluster has positive probability. Let \(X_a\) be the set of all \(x\in\Z\) such that \((x,0)\) belongs to an infinite \(a\)-cluster, and define \(X_b\) in the same way.

We claim that \(X_a\ne\emptyset\) almost surely on \(A\). Otherwise the invariant event \(A'=A\cap\{X_a=\emptyset\}\) has positive probability. There is a box \(B=\{-\ell,\dots,\ell\}\times\{0,\dots,\ell\}\) that with positive probability on \(A'\) meets the infinite \(a\)-cluster. Then this cluster without \(B\) has an infinite component, which is adjacent to a vertex of \(B\) with colour \(a\). So if all vertices of \(B\) get the colour \(a\), then \((0,0)\) is in an infinite \(a\)-cluster. By \eqref{eq:tail} and (A2) it follows that \(A'\) and \(0\in X_a\) occur together with positive probability, a contradiction. The same holds for \(b\).

The law \(\Prob(\,\cdot\mid A)\) is invariant under horizontal translations. A random subset of \(\Z\) with an invariant law is almost surely empty or unbounded in both directions. So almost surely on \(A\) there are \(u<v<w\) with \(u,w\in X_a\) and \(v\in X_b\). The infinite \(a\)-cluster contains a simple path from \((u,0)\) to \((w,0)\). We close it to a Jordan curve by an arc from \((w,0)\) to \((u,0)\) that lies below the bottom row, and that passes below the point \((v,-\frac12)\). This point is inside the curve, since the vertical ray downwards from it crosses the curve once. The vertex \((v,0)\) is not on the path, so it is also inside the curve. Its \(b\)-cluster lies in \(\HH\) and is disjoint from the path, so it does not cross the curve and is finite. This is a contradiction.

(ii) By Theorem~\ref{th:main}, applied on \(\HH\) and on \(\HH^*\cong\Z\times\N\), there is at most one infinite primal cluster and at most one infinite dual cluster. Suppose that both exist with positive probability, and call this event \(A\). Let \(X\) be the set of all \(x\) such that \((x,0)\) is in the infinite primal cluster, and let \(X^*\) be the set of all \(x\) such that \((x+\frac12,\frac12)\) is in the infinite dual cluster and the edge \(e_x=\{(x,0),(x+1,0)\}\) is closed. As in (i), \(X\ne\emptyset\) almost surely on \(A\). The same argument for the dual process shows that almost surely, if there is an infinite dual cluster, it contains some \((x+\frac12,\frac12)\). The state of the edges of the bottom row has no influence on the dual configuration. By the last hypothesis in (ii) and \eqref{eq:tail}, \(X^*\ne\emptyset\) almost surely on \(A\). So almost surely on \(A\) there are \(u\le v<w\) with \(u,w\in X\) and \(v\in X^*\). We take a simple open path from \((u,0)\) to \((w,0)\) and close it as before by an arc below the point \((v+\frac12,-\frac12)\), which is then inside the curve. The segment from this point to \((v+\frac12,\frac12)\) crosses only the edge \(e_v\), which is closed. So \((v+\frac12,\frac12)\) is inside the curve. The infinite dual cluster would have to cross an open edge of the path, a contradiction.\qed

\section{Sharpness}\label{se:sharp}

\subsection{Two directions: proof of Theorem~\ref{th:two}}

Let \(k=d-2\ge1\), and write the vertices of \(\Z^d\) as \((x,z)\) with \(x\in\Z^k\) and \(z\in\Z^2\). Let \(\xi\) be a real algebraic integer of degree \(k+1\), and \(\alpha=(\xi,\xi^2,\dots,\xi^k)\). Let \(\|t\|\) be the distance from \(t\in\R\) to the nearest integer. Let \(|x|=\max_i|x_i|\). There is \(c>0\) with
\begin{equation}\label{eq:bad}
 \|x\cdot\alpha\|\ge c\,|x|^{-k}\qquad\text{for all }x\in\Z^k\setminus\{0\}.
\end{equation}
Indeed, let \(m\) be the integer nearest to \(x\cdot\alpha\). Then \(\beta=x\cdot\alpha-m\) is a nonzero algebraic integer in \(\mathbb Q(\xi)\). The absolute value of its norm is at least \(1\). The norm is the product of \(\beta\) and of its images under the other \(k\) embeddings of \(\mathbb Q(\xi)\) into \(\mathbb C\), and these images are at most \(C|x|\) in absolute value, where \(C\) depends only on \(\xi\) and \(k\).

Let \(u\) be uniformly distributed in \([0,1)\). For an angle \(\varphi\) let \(\gamma(\varphi)\) be an infinite simple path in \(\Z^2\) which starts at \(0\), stays at distance at most \(2\) from the ray \(\{re^{i\varphi}:r\ge0\}\), and depends measurably on \(\varphi\). For \(x\in\Z^k\) let \(\gamma_x\) be the path \(\{x\}\times\gamma(2\pi(u+x\cdot\alpha))\) in \(\Z^d\). All edges of the paths \(\gamma_x\) are open. Given \(u\), all other edges are open independently with probability \(p\), where \(0<p\le1/(4d)\).

A translation by \((y,0)\) replaces \(u\) by \(u-y\cdot\alpha\) modulo \(1\), so the process is invariant under the translations in the first \(k\) directions. Given \(u\) and all other edges, an edge is open with probability \(p\) or \(1\), so the process is uniformly insertion tolerant.

Let \(v\) be a vertex of \(\gamma_0\) at distance \(r\) from \(0\), and \(x\ne0\). The paths \(\gamma_0\) and \(\gamma_x\) lie in the planes \(\{0\}\times\Z^2\) and \(\{x\}\times\Z^2\), and the angle between their rays is \(2\pi\|x\cdot\alpha\|\). By \eqref{eq:bad} the distance from \(v\) to \(\gamma_x\) is at least \(\max(|x|,\,c'r|x|^{-k}-6)\ge c''r^{1/(k+1)}-6\), with constants \(c',c''>0\) that depend only on \(d\) and \(\xi\). We call an open path \emph{outer} if none of its edges belongs to one of the paths \(\gamma_x\). The probability that an outer path of length \(m\) starts at \(v\) is at most \((2dp)^m\le2^{-m}\). The number of vertices of \(\gamma_0\) at distance between \(r\) and \(r+1\) from \(0\) is bounded. So the sum over the vertices \(v\) of \(\gamma_0\) of the probabilities that an outer path joins \(v\) to some \(\gamma_x\), \(x\neq0\), converges, uniformly in \(u\). Hence there is \(r_0\) such that, given \(u\), with probability at least \(1/2\) no vertex of \(\gamma_0\) at distance at least \(r_0\) from \(0\) is joined to another \(\gamma_x\) by an outer path. With positive probability all edges that do not belong to \(\gamma_0\) but have an end in \(\gamma_0\) at distance less than \(r_0\) from \(0\) are closed. Given \(u\), both events are decreasing, so they occur together with positive probability by Harris' inequality.

Then no outer path joins \(\gamma_0\) to another \(\gamma_x\), so the cluster of \(\gamma_0\) contains no other \(\gamma_x\). So \(N\ge2\) with positive probability. The proof of Lemma~\ref{le:N} uses only that the group of translations is infinite and that insertion probabilities are positive. So it applies here and shows that \(N=\infty\) with positive probability.\qed

\subsection{Uniformity}

Let the edges of \(\Z\times\N\) be independent. The edge \(\{(x,y),(x,y+1)\}\) is open with probability \(1-(y+2)^{-2}\), and \(\{(x,y),(x+1,y)\}\) is open with probability \(2^{-y-2}\). Then (A1) and (A2) hold. A column \(\{x\}\times\N\) has only open edges with probability \(\prod_{m\ge2}(1-m^{-2})=\frac12\). All edges between two neighbouring columns are closed with probability at least \(1-\sum_y2^{-y-2}=\frac12\). So with probability at least \(\frac18\) a column is an infinite cluster, and by ergodicity there are almost surely infinitely many infinite clusters. The same construction works on \(\Z^k\times\N\), where a column has \(2k\) neighbouring columns. So (A3) cannot be dropped in Theorem~\ref{th:main}. In this example the probabilities \(\delta_y=2^{-y-2}\) at height \(y\) are summable. On \(\Z^k\times\N\) the proof of Theorem~\ref{th:main} also works if we keep (A1) and (A2) and replace (A3) by the condition that the conditional insertion probabilities of the horizontal edges at height \(y\) are at least \(\delta_y\), where \(\sum_y\delta_y^m=\infty\) for every \(m\). We do not know what happens in between, for example if the insertion probabilities at height \(y\) are of order \(1/y\).

On \(\Z^k\times\Z\) it is not enough that \(\cH\) is unbounded above. For \(k=1\), put the mirror image of this example on \(\Z\times\{0,-1,-2,\dots\}\), and let all other edges of \(\Z^2\) be independent and open with probability \(\frac12\). With probability at least \(\frac1{16}\) a column \(\{x\}\times\{0,-1,\dots\}\) is an infinite cluster: its edges are open, the edges to the two neighbouring columns are closed, and the edge from \((x,0)\) to \((x,1)\) is closed. The case \(k\ge2\) is similar.

Some insertion is needed: if exactly the vertical edges are open, every column is an infinite cluster.

\subsection{The bottom row}

The analogue of Theorem~\ref{th:half}(i) in the full plane is false, even with much stronger hypotheses. H\"aggstr\"om and Mester \cite{HM} constructed a site percolation process on \(\Z^2\) with two colours that is invariant under all translations, has uniform finite energy, and has almost surely an infinite cluster of each colour. If the two colours are exchanged with probability \(\frac12\), independently of the rest, one gets such a process whose law is also symmetric under the exchange. So invariance, uniform finite energy and symmetry do not exclude coexistence in the plane. By the theorem of Burton and Keane such a process has exactly one infinite cluster of each colour. By Theorem~\ref{th:half}(i) at most one of the two colours has an infinite cluster in the restriction of the process to a half-plane with horizontal or vertical boundary. In our proof the bottom row is what forces the two clusters to block each other. In the plane there is no such line: two clusters can wind around each other in the manner of a spanning tree and its dual (see \cite[Section~2]{HM} and \cite[Section~5]{KK}).

\section{Applications}\label{se:app}

If the joint law of the configuration and of the disorder is invariant under all translations of \(\Z^d\), then the statements in this section on uniqueness for one colour or for bonds follow from \cite{BK,GKN}. The cases that do not follow in this way are the half-spaces with a boundary effect and the laws that are invariant only in the horizontal directions. Some of them were known before (Section~\ref{se:earlier}).

The hypotheses are often easier to check if more is given than the configuration itself. The following remark is useful for this. Let \(\cG\) be a \(\sigma\)-field that contains the configuration off \(F\), and suppose that \(\Prob(F\text{ open}\mid\cG)\ge X\) for a random variable \(X>0\). Then \(p_F\ge\E[X\mid\text{configuration off }F]>0\). If \(p_F<\delta\), then by Markov's inequality the conditional probability of \(X<2\delta\) given the configuration off \(F\) is at least \(\frac12\). So
\begin{equation}\label{eq:X}
 \Prob(p_F<\delta)\le2\,\Prob(X<2\delta).
\end{equation}

\subsection{Independent edges in layers}

Let the edges of \(\Z^d\), \(d\ge2\), be independent. A horizontal edge at height \(h\) is open with probability \(p_h>0\), and an edge between the heights \(h\) and \(h+1\) with probability \(r_h>0\). If neither \(p_h\to0\) as \(h\to\infty\) nor \(p_h\to0\) as \(h\to-\infty\), then there is almost surely at most one infinite cluster. This follows from Theorem~\ref{th:main}, where \(\cH\) is a set of heights on which \(p_h\) is bounded below. It contains the result of \cite{LMSV} for one hyperplane of defects with \(p,q\in(0,1)\), and the critical value of \(p\) plays no special role in the proof. The sequences can also be random, since we can apply the result for given sequences. If their law is stationary in \(h\), the uniqueness follows from \cite{GKN}. Here stationarity is not needed.

\subsection{Random-cluster models with random weights}

Let \(q>0\), and let \((w_e)\) be random edge weights on the nearest-neighbour edges, with values in \((0,1]\). We consider a random pair of weights and a bond configuration on \(\V\) such that for every edge \(e\)
\begin{equation}\label{eq:FK}
 \Prob(e\text{ open}\mid w,\text{ all other edges})\ \text{ lies between }\ w_e\ \text{ and }\ \frac{w_e}{w_e+q(1-w_e)} .
\end{equation}
In finite volume and with any boundary condition, the random-cluster measure with weights \(w\) satisfies this, because the conditional probability has one of these two values \cite{Gr}. The bounds in \eqref{eq:FK} are preserved by joint weak limits, since they are continuous in \(w_e\), and we assume that the limiting weights are still positive. An external field or a boundary field can be represented by edges to an additional vertex. Then \eqref{eq:FK} also holds if the state of these edges is given, and we count only the clusters in \(\V\).

Let the joint law be invariant under horizontal translations, and suppose that there is a set \(\cH\) as in (A3) such that
\begin{equation}\label{eq:w}
 \lim_{\varepsilon\to0}\ \sup_e\ \Prob(w_e<\varepsilon)=0,
\end{equation}
where the supremum is over the horizontal edges with height in \(\cH\). This is the case for constant weights, for i.i.d.\ weights, and for weights that are i.i.d.\ in each layer, with a law that depends on the height, if these laws are tight in \((0,1]\) along \(\cH\). The weights near a boundary are arbitrary. Let \(\rho_q(w_e)>0\) be the smaller of the two values in \eqref{eq:FK}. For finite \(F\) the product of the numbers \(\rho_q(w_e)\) over \(e\in E(F)\) is a lower bound for the conditional probability that \(F\) is open, given \(w\) and the configuration off \(F\). So by \eqref{eq:X} the hypotheses (A2) and (A3) hold, and Theorem~\ref{th:main} gives at most one infinite cluster on \(\Z^d\) and on \(\Z^{d-1}\times\N\), for all \(d\ge2\) and all \(q>0\). For \(q<1\) no positive association is available. By Theorem~\ref{th:ext} the same holds if there are also horizontal edges of arbitrary length with weights in \([0,1]\), as long as \(\sum_y\E w_{\{(0,h),(y,h)\}}<\infty\) for every \(h\), since the conditional probability in \eqref{eq:FK} is at most \(\max(1,1/q)\,w_e\). Condition \eqref{eq:w} is needed only for the nearest-neighbour edges.

In the half-plane suppose in addition that \(w_e<1\) for all \(e\), and that \eqref{eq:w} holds with \(1-w_e\) in place of \(w_e\) and with a supremum over the vertical edges at infinitely many heights. Then the hypotheses hold in the same way for the dual configuration. By Theorem~\ref{th:half}(ii) there is no coexistence of primal and dual infinite clusters. For constant weights and laws that are invariant under all translations of \(\Z^2\) this is in \cite{KK}.

\subsection{Ising and Potts models with fields and random couplings}

Let \(q\ge2\) be an integer. We consider the Potts model on \(\V\) with spins \(\sigma_x\in\{1,\dots,q\}\) and energy
\[
 -\sum_{\{x,y\}}J_{xy}\,\1\{\sigma_x=\sigma_y\}-\sum_xb_x(\sigma_x),
\]
with real couplings \(J_{xy}\) of either sign, for all pairs of vertices, and fields \(b_x:\{1,\dots,q\}\to\R\). For \(q=2\) this is the Ising model. Let \(s_x=\sum_y|J_{xy}|+\max_a|b_x(a)|\). We assume that \((J,b)\) is random, with \(s_x<\infty\) almost surely for all \(x\), and that there is a set \(\cH\) as in (A3) with
\begin{equation}\label{eq:sx}
 \lim_{M\to\infty}\ \sup_{h\in\cH}\ \Prob\bigl(s_{(0,h)}>M\bigr)=0 .
\end{equation}
Let \(0<\beta<\infty\), and let \(\Gamma\) be a random Gibbs state of the model at inverse temperature \(\beta\), such that the law of \((J,b,\Gamma)\) is invariant under horizontal translations. Given \((J,b,\Gamma)\) let \(\sigma\) and \(\sigma'\) be independent with law \(\Gamma\).

\begin{corollary}\label{co:potts}
\begin{enumerate}
\item[\textup{(i)}] On \(\Z^d\) and on \(\Z^{d-1}\times\N\), \(d\ge2\), almost surely \(\sigma\) has at most one infinite cluster of each colour. There is at most one infinite cluster of vertices with \(\sigma_x=\sigma'_x\), and at most one infinite cluster of vertices with \(\sigma_x\ne\sigma_x'\).
\item[\textup{(ii)}] In the half-plane \(\HH\) almost surely \(\sigma\) has at most one infinite one-colour cluster, for all colours together. The clusters of \(\{\sigma=\sigma'\}\) and the clusters of \(\{\sigma\ne\sigma'\}\) together contain at most one infinite cluster.
\end{enumerate}
\end{corollary}
\begin{proof}
Let \(F\) be finite. If \(\sigma\) is changed only on \(F\), then the energy changes by at most \(2\sum_{x\in F}s_x\). So given \(J\), \(b\), \(\Gamma\), \(\sigma'\) and \(\sigma\) off \(F\), every configuration on \(F\) has conditional probability at least \(X=q^{-|F|}\exp(-2\beta\sum_{x\in F}s_x)\). In particular this holds for a constant configuration, for \(\sigma'\) and for a configuration that differs from \(\sigma'\) everywhere on \(F\). By \eqref{eq:X} and \eqref{eq:sx} the hypotheses (A2) and (A3) hold for every colour of \(\sigma\) and for both values of \(\1\{\sigma=\sigma'\}\). So the claims follow from Theorem~\ref{th:main} and Theorem~\ref{th:half}(i).
\end{proof}

The corollary applies to all horizontally invariant Gibbs states of the Ising and Potts models in a half-space with an arbitrary finite boundary field that is constant along the boundary, or whose law is invariant along the boundary. It applies to horizontally invariant Gibbs states on \(\Z^d\) that are not invariant under vertical translations, as the interface states of Dobrushin \cite{Do} for the Ising model in three dimensions at low temperature. It also applies to couplings that depend only on the heights of \(x\) and \(y\) and on \(|x-y|\), if \(s_x\) is finite for all \(x\) and bounded along \(\cH\), and to i.i.d.\ nearest-neighbour couplings. The interaction can have long range in all directions, but the clusters are defined by nearest neighbours. For the ferromagnetic nearest-neighbour Ising model on \(\Z^2\) without field, below the critical temperature, it was known that a half-plane contains at most one infinite cluster of each sign \cite{Ru}, \cite[Lemma~4.1]{GH}.

\subsection{Spin glasses}

Now let \(q=2\) and \(b=0\), write the Ising spins as \(\sigma_x\in\{-1,1\}\), and let the couplings be random, of nearest-neighbour type and with a law that is invariant under horizontal translations and satisfies \eqref{eq:sx}. This includes i.i.d.\ couplings. The clusters of constant overlap \(\sigma_x\sigma'_x\) are called \emph{overlap clusters}. By Corollary~\ref{co:potts} there is at most one infinite overlap cluster of each sign on \(\Z^d\) and on \(\Z^{d-1}\times\N\), and at most one for both signs together in the half-plane. In the half-plane this is \cite[Theorem~2(i)]{PeiO} if the couplings are tight at all heights. In that paper the two replicas may also have different Gibbs states. A \emph{pure state} is an extreme point of the set of all Gibbs states for given \(J\).

\begin{corollary}\label{co:sg}
Let \(\V=\Z^2\), and let \(\Gamma\) be invariant under the global flip \(\sigma\mapsto-\sigma\). Then almost surely, if \(\Gamma\) is a pure state, the restriction of the overlap to \(\HH\) has no infinite cluster.
\end{corollary}
\begin{proof}
For a sign \(a\) let \(A_a\) be the event that the restriction of the overlap to \(\HH\) has an infinite cluster with overlap \(a\). It does not change if finitely many spins are changed. Let \((J,\Gamma)\) be given, with \(\Gamma\) pure. Then \(\Gamma\) is trivial on tail events, and so is \(\Gamma\otimes\Gamma\): for fixed \(\sigma'\) the event is a tail event for \(\sigma\), so it has \(\Gamma\)-probability \(0\) or \(1\), and this probability is a tail function of \(\sigma'\), so it is constant. Since \(\Gamma\) is invariant under the flip, \(A_1\) and \(A_{-1}\) have the same conditional probability. So either both occur almost surely or neither does. The restriction of the overlap to \(\HH\) satisfies the hypotheses of Theorem~\ref{th:half}(i), since the bound \(X\) from the proof of Corollary~\ref{co:potts} applies. So almost surely \(A_1\) and \(A_{-1}\) do not both occur. Hence almost surely, if \(\Gamma\) is pure, neither occurs.
\end{proof}

Machta, Newman and Stein \cite{MNS} studied how spin-glass order is reflected in the percolation of two kinds of two-replica clusters, which are both contained in overlap clusters. They speculated that two dimensions do not in general leave room for two disjoint infinite clusters \cite[Section~V]{MNS}. In the half-plane this is true for overlap clusters by \cite[Theorem~2(i)]{PeiO} and Corollary~\ref{co:potts}(ii), and Corollary~\ref{co:sg} relates their percolation to order. For i.i.d.\ couplings on \(\Z^2\) the pairs \((J,\Gamma)\) in the corollary include all joint limits in law of the couplings and the Gibbs measures of boxes with periodic boundary conditions. If the Gibbs state is pure in such a limit, for example if it is unique, then infinite overlap clusters could exist only without an infinite connected part in any half-plane with horizontal or vertical boundary. If they exist, then by symmetry there is exactly one of each sign. We cannot exclude this. The example of H\"aggstr\"om and Mester shows that invariance, finite energy and symmetry do not suffice, so an argument would have to use more about the Gibbs measures or the couplings. For i.i.d.\ couplings in the half-plane, the limit of boxes with periodic sides is a mixture of two different pure states if and only if overlap clusters percolate \cite[Theorem~1]{PeiO}.

\section*{AI assistance}
AI tools were used to find the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}